\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The exact connectivity boundary for binary EF1 reconfiguration},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{The exact connectivity boundary for binary EF1 reconfiguration}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
When an allocation manager replaces one fair allocation of indivisible goods with another, each local step may also have to be fair. For binary additive valuations, we show that the graph of allocations that are envy-free up to one good is connected for every profile exactly when there are at most four agents or at most two more goods than agents. A move transfers a single good or swaps two goods. Outside this range, disconnected endpoints can have identical bundle sizes. For every profile, the allocations that assign each approved good to an approver induce a nonempty connected subgraph. We join these allocations by moves guided by a square potential, reach them by welfare improvements in the two positive regimes, and construct a disconnected example at the first excluded number of goods.
\end{abstract}

\vspace{4pt}

\section{Introduction}\label{sec:intro}
An allocation manager may need to redistribute equipment among teams while keeping the allocation fair during the handover. When the equipment is indivisible, even a fair target can be hard to implement if each step can change only one or two owners. We study this issue under envy-freeness up to one good (EF1), which requires that any envy can be removed by ignoring at most one good in the other agent's bundle. Binary valuations model settings in which each team can identify the items it can use and values each usable item equally.

Let $N=\{0,\ldots,n-1\}$, where $n\ge1$, and let $M$ consist of $m\ge0$ labeled goods. Each agent $i$ has additive valuations with $v_i(g)\in\{0,1\}$ and \emph{approves} $g$ if $v_i(g)=1$. An allocation $A=(A_i)_{i\in N}$ partitions $M$ into possibly empty bundles. Write $s_i=v_i(A_i)$. With binary valuations, EF1 is equivalent to
\begin{equation}\label{eq:ef1}
 v_i(A_j)\le s_i+1 \qquad(i\ne j).
\end{equation}
The EF1 graph has EF1 allocations as vertices. An edge transfers one good between distinct agents or swaps one good from each of two distinct agents. The bundle sizes can change along a path. The count $m$ includes goods approved by nobody.

\begin{theorem}\label{thm:boundary}
For fixed $n,m$, the EF1 graph is connected for every binary additive valuation profile if and only if $n\le4$ or $m\le n+2$. For every $n\ge5$ and $m\ge n+3$, some profile has two EF1 allocations with the same bundle-size vector in different components.
\end{theorem}

A good is \emph{misallocated} if it has an approver and its owner disapproves it. An allocation with no such good is \emph{clean}. With binary valuations, cleanliness is equivalent to maximizing utilitarian welfare $W(A)=\sum_i s_i$ over all allocations.

\begin{lemma}\label{lem:clean}
For every binary additive valuation profile, the clean EF1 allocations induce a nonempty connected subgraph.
\end{lemma}

Igarashi et al.~\cite[Theorem A.3]{igarashi} proved binary EF1 connectivity for two agents when both moves are allowed. With swaps alone, their Theorem~4.8 gives binary disconnection with three or more agents even at a fixed bundle-size vector. Frank and Suksompong~\cite[Theorems 5.2--5.4]{frank} exhibited binary disconnection with $n+5$ goods for each $n\ge5$, obtained transfer paths that maintain envy-freeness up to two goods for arbitrary binary EF1 endpoints, and proved mixed-move connectivity for recursively balanced endpoints through recursively balanced allocations. Theorem~\ref{thm:boundary} extends the universal binary EF1 guarantee to three and four agents and to the sparse regime $m\le n+2$. The construction settles the two intermediate cases $m=n+3$ and $m=n+4$ for all $n\ge5$.

Section~\ref{sec:clean} uses the improving-path criterion and square potential of Frank and Suksompong~\cite[proof of Theorem 5.3]{frank} to build EF1 paths among clean allocations. Sections~\ref{sec:four} and~\ref{sec:sparse} give paths to this subgraph in the two positive regimes. Section~\ref{sec:obstruction} gives a disconnected instance at $m=n+3$ and extends it to larger $m$.

\section{Connectivity of clean allocations}\label{sec:clean}
For this section ignore goods approved by nobody. Any path on the remaining goods lifts with the ignored goods kept at their original locations. Individual transfers then send these goods to their target owners without affecting any valuation. With this convention the load $d_i=|A_i|$ of a clean bundle equals $s_i$. Put $\Phi(A)=\sum_i d_i^2$. Draw an arc $i\to j$ if $j\ne i$ approves some good in $A_i$. A simple directed path is \emph{improving} if its initial load exceeds its terminal load by at least two. Transferring one witnessing good per arc simultaneously is a clean reassignment. Only the endpoint loads change, and $\Phi$ decreases.

\subsection{Characterizing the minima}\label{sec:minima}
For another clean allocation $B$, draw one arc for each good whose owner differs, from its owner in $A$ to its owner in $B$. Put $\delta_i=|B_i|-d_i$. Balance the multigraph by adding $-\delta_i$ arcs from an auxiliary vertex to each agent with $\delta_i<0$, and $\delta_i$ arcs from each agent with $\delta_i>0$ to the auxiliary vertex. Decompose the balanced graph into simple directed cycles by repeatedly removing a cycle. Removing the auxiliary vertex from the resulting cycles leaves cycles of goods and a family $\mathcal P$ of simple paths from net losers to net gainers. Each path contributes one unit of net outflow at its start and one unit of net inflow at its end. If $p^-$ and $p^+$ are its start and end, expanding the squares gives
\begin{equation}\label{eq:potential}
\begin{split}
 \Phi(B)-\Phi(A)
  &=2\sum_{p\in\mathcal P}(d_{p^+}-d_{p^-}+1)\\
  &\quad+\sum_i(\delta_i^2-|\delta_i|).
\end{split}
\end{equation}
Indeed, $\sum_i d_i\delta_i=\sum_{p\in\mathcal P}(d_{p^+}-d_{p^-})$ and $\sum_i|\delta_i|=2|\mathcal P|$. If there is no improving path at $A$, every term on the right is nonnegative. Thus the minima of $\Phi$ over clean allocations are exactly those with no improving path. A minimum exists because each good can be assigned to an approver. It satisfies EF1, since a violation $v_i(A_j)\ge d_i+2$ would give an improving arc $j\to i$.

\subsection{Descending from a clean EF1 allocation}\label{sec:descent}
If there is an improving path, choose one starting at a largest possible load $a$ and, among those, of shortest length $k$. Denote its start by $x$. If $x$ approved a good at an owner of load greater than $a$, that owner could reach the same endpoint via $x$. Erasing any cycles would give an improving path from a larger start. Hence every bundle valued by $x$ has load at most $a$.

If $k=1$, transfer a good witnessing the arc to a smallest-load approver other than $x$, whose load is at most $a-2$. If $k>1$, every internal vertex has load $a-1$. A smaller internal load would give a shorter improving prefix. An internal load of at least $a$ would give an improving suffix with a larger start or with the same start load and fewer arcs. Transfer the first witnessing good to the first successor. Every approver other than $x$ has load at least $a-1$, since a smaller approver would give a one-arc improvement from $x$.

In both cases, the recipient's old load $r$ is at most $a-1$, and every other approver except $x$ has load at least $r$. The recipient gains self-value. A third party approving the good values the enlarged bundle at most $r+1$, and other third parties see no increase. The donor's new load is $a-1$, and its value for any other bundle is at most $a$, since the recipient's new load is at most $a$ and all other bundles valued by the donor had load at most $a$. Thus the transfer is clean and EF1.

For $k=1$, the transfer decreases $\Phi$. For $k>1$, the two loads $a,a-1$ exchange values. The old suffix still has its witnesses, so it is improving from load $a$ with length $k-1$. Recomputing the path therefore strictly increases $(a,-k)$ lexicographically whenever $\Phi$ is unchanged. The range of $\Phi$ and of these pairs is finite, so repetition reaches a minimum.

\subsection{Joining two minima}\label{sec:join}
Take minima $A,B$ and apply the decomposition from Section~\ref{sec:minima}. By \eqref{eq:potential}, every difference path has total load drop one. Such a path, or any cycle with unequal loads, has an arc with a positive drop. Every such drop is one because no arc improves. Transferring that good to its target keeps $\Phi$ at its minimum and preserves EF1.

Consider instead a cycle of equal load $d$. Write $g_i$ for the good traveling from agent $a_i$ to $a_{i+1}$, with indices modulo the cycle length $\ell$. In a minimum, any larger owner of a good approved by a cycle agent has load $d+1$, and any smaller approver of a cycle good has load $d-1$. Otherwise an arc would be improving.

\begin{enumerate}
\item If a larger owner has a good $b$ approved by a cycle agent, index the cycle so that this agent is $a_0$. Lend $b$ to $a_0$, send $g_0,\ldots,g_{\ell-1}$ to their targets in order, and return $b$. Each transfer goes from load $d+1$ to $d$ and keeps the allocation at a clean minimum.
\item If a smaller agent approves a cycle good, index the cycle so that this good is $g_0$. Transfer $g_0$ to that agent, send $g_{\ell-1},\ldots,g_1$ to their targets in order, and send $g_0$ from the temporary owner to $a_1$. Each transfer goes from load $d$ to $d-1$ and keeps the allocation at a clean minimum.
\item Otherwise let $j$ be the first index in $\{1,\ldots,\ell-1\}$ for which $a_0$ approves $g_j$. It exists because $a_0$ is the target of $g_{\ell-1}$. If $j=1$, swap $g_0$ and $g_1$, preserving cleanliness and $\Phi$. If $j>1$, send $g_0,\ldots,g_{j-1}$ to their targets in order and then send $g_j$ to $a_0$. All moves are clean. After the transfer of $g_{t-1}$ for $1\le t\le j$, the only enlarged bundle is $A_{a_t}$, of load $d+1$. Agent $a_0$ has load $d-1$ and disapproves $g_t$ in that bundle if $t<j$, or the incoming $g_{j-1}$ if $t=j$. Its valuation for the enlarged bundle is thus at most $d$. All other cycle bundles have load at most $d$, and $a_0$ approves no good at an outside owner of load greater than $d$. Every other agent with load at least $d$ can tolerate all the changed bundles. Each smaller outside agent disapproves all the moved goods and sees no change. These comparisons prove EF1 at intermediate states. The last transfer restores all loads and hence the minimum.
\end{enumerate}

Each operation ends at a minimum, assigns at least one differing good to its target, and leaves every previously correct good at its owner when the operation finishes. Recomputing the decomposition after each operation reaches $B$. Apply descent to both clean EF1 endpoints, join the minima, and reverse the descent from the target. This proves Lemma~\ref{lem:clean}.

\section{Reaching a clean allocation with at most four agents}\label{sec:four}
For a move between $a$ and $b$, let $g$ go from $a$ to $b$ and $h$ from $b$ to $a$, with $v_i(h)=0$ for every $i$ if there is no return good. Define $\Delta_i=v_i(g)-v_i(h)$. The welfare gain is $\Delta_b-\Delta_a$. For a strict gain, the binary range of each $\Delta_i$ implies $\Delta_a\le0\le\Delta_b$. Thus each participant's self-value weakly increases and its value for the other participant's bundle weakly decreases. For $i\ne j$ put $D_{ij}=v_i(A_j)-s_i$, and call $i\to j$ tight if $D_{ij}=1$. A third agent $i$ blocks a strict gain exactly when $\Delta_i=1$ and $i\to b$ is tight, or $\Delta_i=-1$ and $i\to a$ is tight.

\begin{lemma}\label{lem:four}
Every nonclean EF1 allocation with four agents admits an EF1 transfer or swap that strictly increases welfare.
\end{lemma}

\begin{proof}
We give an exact, finite certificate proof. Set aside goods with no approver, keeping their owners fixed when lifting a move. A misallocated good with a unique approver can be transferred to that agent. Otherwise, relabel one misallocated good so that its owner is $0$ and its approver set is either $\{1,2\}$ or $\{1,2,3\}$. This is the required type at the root of the verification.

A type $t=(o,S)$ specifies an owner and a nonempty approver set. There are $4(2^4-1)=60$ types. Let $x_t$ be the count of type $t$. For the $12$ ordered pairs of distinct agents,
\begin{equation}\label{eq:types}
 D_{ij}=\sum_{t=(o,S)}
 {\bf1}_{i\in S}({\bf1}_{o=j}-{\bf1}_{o=i})x_t.
\end{equation}
The move test depends only on the tight graph and the moved types. A transfer needs a positive count of its type, and a swap needs positive counts of two types with different owners. The counts in \eqref{eq:types} can be arbitrary nonnegative integers.

Fix a tight graph and suppose no strict improvement is possible. Forbid types with an improving transfer and declare two types incompatible if they have an improving swap. At each node, let $F$ be the types known to occur, and $U$ the types still allowed, excluding those incompatible with any member of $F$. If the required root type has a transfer, the graph is already excluded. Otherwise certificates combine up to five distinct valid inequality rows, using $D_{ij}\ge1$ and $-D_{ij}\ge-1$ for tight pairs and $-D_{ij}\ge0$ for the others. A node sums its rows to obtain
\begin{equation}\label{eq:branch}
 c\cdot x\ge b,\qquad c_t\le0\ (t\in F),\qquad b>\sum_{t\in F}c_t.
\end{equation}
If no positive-coefficient type in $U$ occurs, then $x_t\ge1$ for $t\in F$ and $x_t=0$ for $t\notin U$ imply $c\cdot x\le\sum_{t\in F}c_t$. Thus at least one allowed positive-coefficient type must occur. The certificate branches over all such types, adding each to $F$ and deleting its incompatible types on the corresponding branch. A node with no such type proves infeasibility. Each branch adds a new type, so its depth is bounded by $60$ independently of $m$.

For example, for the required type $(0,\{1,2\})$, take the tight pairs to be $(0,1),(1,2),(1,3),(2,1),(3,0)$. The first row sum is $D_{12}+D_{21}\ge2$. Applying the transfer and swap tests leaves $(2,\{0,1,3\})$ as its sole allowed positive-coefficient type, and the root type has coefficient zero. After requiring this second type and removing its incompatible types, the row sum $D_{01}+D_{13}+D_{30}\ge3$ has no allowed positive coefficient. Both required types have coefficient zero, so the sole branch ends in contradiction.

The supplied checker enumerates all $2^{12}$ graphs for each of the two required types. For $\{1,2\}$, two reciprocal tight arcs block the transfers, leaving $1{,}024$ graphs. For $\{1,2,3\}$, each approver needs an incoming tight arc from another approver, leaving $3^3 2^6=1{,}728$ graphs. The checker reconstructs the rows, coefficients and complete branch lists from the move test and \eqref{eq:types}. It verifies all $2{,}752$ trees, with $4{,}499$ nodes in total, using exact integer arithmetic. The certificate therefore excludes a counterexample for every multiplicity vector.
\end{proof}

For fewer than four agents, add empty agents that approve nothing. The extension is EF1. An added agent cannot participate in a swap, and a transfer to it cannot increase welfare. Lemma~\ref{lem:four} thus gives a strict improvement among the original agents. For any $n\le4$, iterate these moves until clean, since $W$ is integer and $W\le m$.

\section{Reaching a clean allocation with at most \texorpdfstring{$n+2$}{n+2} goods}\label{sec:sparse}
Fix a component and maximize $(W,\#\{\text{nonempty bundles}\})$ lexicographically in it. Suppose a misallocated good exists. Every move below sends goods disapproved by their current owners, so the participants' self-values cannot fall and their valuations of one another's bundles cannot rise. Only third parties that approve a newly arriving good can block. A changed bundle of size at most two can block only through an observer of self-value zero who approves both goods. Also, a singleton owner of self-value zero cannot approve a misallocated singleton good $x$ held by another agent. Swapping the two singletons would preserve EF1 and strictly raise welfare.

\paragraph{An empty bundle.}
If a nonsingleton holds a good disapproved by its owner, transfer it to an empty bundle. The donor loses no self-value and the enlarged bundle has size one. This increases the objective by raising occupancy and weakly raising welfare. Consequently all nonsingletons are fully approved by their owners. Take a misallocated singleton good $x$. Transfer it to an empty approver if there is one. Otherwise, a singleton approver can safely receive $x$: empty agents and zero-self-value singleton agents cannot block, and nonsingleton owners have positive self-value. If all approvers hold nonsingletons, choose an approver with smallest bundle. Every approving third party has self-value at least the recipient's old size and can tolerate the extra good. Each of these transfers raises welfare.

\paragraph{At most two doubletons and all other bundles singletons.}
Suppose first that a misallocated singleton good $x$ exists. If a doubleton owner of self-value zero approves $x$, swap $x$ for a good of that doubleton. The only possible blocker is the other doubleton owner with self-value zero who approves $x$. By EF1 that agent approves at most one good of the receiving doubleton. Choose that good for the swap if it exists, so the blocker values the changed bundle at most one. If no doubleton owner of self-value zero approves $x$, transfer $x$ to a singleton approver, or swap it for a disapproved good at an approving doubleton. No third party of self-value zero approves $x$. If neither option exists, every approver has self-value two and any can receive $x$, since all other approvers can tolerate a bundle of size three.

Now suppose there is no misallocated singleton. Each zero-self-value singleton holds a good approved by nobody. If its owner approves a misallocated good, swap those goods. For third parties, the bundle that receives the universally disapproved good cannot increase in value and the other bundle remains a singleton. Excluding such swaps, no zero-self-value singleton agent approves a misallocated good. Take a misallocated good $g$ in a doubleton. If another doubleton owner has self-value zero and approves $g$, swap $g$ for either of its goods. Each moved good is misallocated or universally disapproved, so the singleton observers of self-value zero approve neither, and everyone else can tolerate changed doubletons. In the remaining case, transfer $g$ to a singleton approver if one exists, since each approving third party has positive self-value. Otherwise the other doubleton owner is the sole approver, so a transfer there is safe. All the indicated moves strictly raise welfare.

\paragraph{One tripleton and all other bundles singletons.}
If all misallocated goods lie in the tripleton, the preceding swap for a universally disapproved singleton or the transfer to a singleton approver applies. Otherwise pick a misallocated singleton good $x$. If only the tripleton owner approves $x$, transfer it there. If a singleton owner approves $x$, transfer it to that owner unless the tripleton owner blocks. Such a blocker has self-value zero and approves $x$. In that case transfer any good from the tripleton to the holder of $x$. The former owner disapproves the moved good. Zero-self-value third parties disapprove $x$ and thus value the new doubleton containing $x$ at most one. The donor's bundle has only lost a good. The remaining observers can tolerate doubletons. This EF1 transfer weakly raises welfare. If the gain is zero, $x$ is still misallocated and the preceding doubleton argument gives a strict gain from the new allocation, which lies in the same component.

When all bundles are nonempty, their total size in excess of one per agent is at most two. The cases therefore exhaust all possibilities, contradicting maximality in any component without a clean allocation. The moves also give an explicit way to reach a clean allocation: take the indicated gains until clean, with any zero-welfare split of a tripleton immediately followed by a strict gain. Zero-welfare transfers into an empty bundle increase occupancy. Finiteness of the objective then gives termination. By Lemma~\ref{lem:clean}, in either positive regime we can clean both endpoints, join the clean allocations, and reverse the cleanup from the target. This proves the connectivity part of Theorem~\ref{thm:boundary}.

\clearpage
\section{A disconnected instance at \texorpdfstring{$n+3$}{n+3} goods}\label{sec:obstruction}
Start with five agents, with $P=\{0,1,2\}$ and $Q=\{3,4\}$. Table~\ref{tab:witness} gives the initial allocation and all approvals. Self-values are zero and cross-values are at most one, so this is EF1.

\begin{table}[!htbp]
\centering
\begin{tabular}{@{}cll@{}}
\toprule
Owner & Goods & Approver sets in order\\
\midrule
$0$ & $a,b$ & $\{1,3\},\ \{2,4\}$\\
$1$ & $c,d$ & $\{2,3\},\ \{0,4\}$\\
$2$ & $e,f$ & $\{0,3\},\ \{1,4\}$\\
$3$ & $x$ & $\{0,1,2\}$\\
$4$ & $y$ & $\{0,1,2\}$\\
\bottomrule
\end{tabular}
\caption{Initial owners and approver sets in the eight-good instance.}\label{tab:witness}
\end{table}

In a transfer from $P$, the good's $P$-approver blocks unless that agent is the recipient. Indeed, the approver values every other bundle at one. If that agent is the recipient, the good's $Q$-approver blocks because it approves one good already held by each member of $P$. In a transfer from $Q$, choose a nonparticipating agent in $P$. That agent approves the incoming good and already values the recipient's bundle at one. In either transfer case the blocker retains self-value zero and sees a value of two.

A swap across $P$ and $Q$ is blocked by the $P$-approver of the retained good in the changed doubleton, since that approver also approves the incoming singleton good. For swaps within $P$, cyclic symmetry reduces the owners to $0,1$. Swaps $(a,c),(a,d),(b,c),(b,d)$ respectively put the pairs $(b,c),(b,d),(a,c),(c,b)$ into the same bundle. Nonparticipants $2,4,3,2$, respectively, approve both goods in those pairs. Hence the only legal swaps are within $Q$, where all singleton goods have the same approver set. The rotated allocation that sends the doubletons of $0,1,2$ to $1,2,0$, respectively, is EF1. Each member of $P$ then has self-value one and all cross-values are at most one. This allocation has the same bundle sizes as the start and cannot be reached.

For $n>5$, add copies of agent $3$'s valuation on the original goods. Give each new agent a singleton good approved exactly by $P$ and set all agents' values for these goods accordingly. Both endpoints remain EF1 because each copy approves exactly one good per doubleton. With $Q$ enlarged to include the copies, the same transfer and cross-group swap blockers apply to any singleton good, and the original blockers for swaps within $P$ remain. This argument holds at every permutation of the singleton goods within $Q$, and all such permutations can be achieved by swaps. The start component therefore consists exactly of those permutations, excluding the rotated endpoint. The construction has $6+(n-3)=n+3$ goods.

For larger $m$, add goods approved by nobody in the same bundles at both endpoints. Deleting them preserves all valuation comparisons and maps each padded move to a transfer, a swap, or an unchanged allocation. A padded path would project to a path between the original endpoints. This proves the negative direction of Theorem~\ref{thm:boundary}.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} accompanying this preprint contains the exact-arithmetic verification programs, data certificates, and reproduction instructions.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}